\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Quenched mixing of random walk on supercritical dynamical percolation for every p > p\_c},pdfauthor={Yan Ru Pei},pdfkeywords={dynamical percolation, random walk, mixing time, quenched mixing, evolving sets, supercritical percolation, giant cluster}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\TV}[1]{\|#1\|_{\mathrm{TV}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\tmix}{t_{\mathrm{mix}}}
\newcommand{\ov}{\operatorname{ov}}
\newcommand{\lev}{\operatorname{lev}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Ph}{\widehat{\mathbf P}}
\newcommand{\Eh}{\widehat{\mathbf E}}
\newcommand{\cG}{\mathcal G}
\newcommand{\cF}{\mathcal F}
\newcommand{\Lk}[2]{L_{\le #1}(#2)}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Quenched mixing of random walk on supercritical\\dynamical percolation for every \(p>p_c\)}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider random walk on dynamical percolation on the discrete torus \(\Z_n^d\), \(d\ge2\): every edge refreshes its state at rate \(\mu\le1/2\) and is then open with probability \(p\), and the walker jumps at rate one across a uniformly chosen incident edge if that edge is open. For \(p>p_c(\Z^d)\) with \(\theta(p)>1/2\), Peres, Sousi and Steif proved that, for typical environments, the quenched mixing time is at most \((\log n)^a(n^2+1/\mu)\), which confirms up to a polylogarithmic factor the order \(n^2+1/\mu\) put forward by Peres, Stauffer and Steif; for every \(p>p_c\) they proved the corresponding bound for mixing at a randomised stopping time. We prove the bound at deterministic times for every \(p\in(p_c(\Z^d),1)\): there is \(a=a(d,p)\) such that \(\tmix(n^{-3d},\eta)\le(\log n)^a(n^2+1/\mu)\) outside an event of environments of probability at most \(n^{-d}\). The result holds up to polylogarithmic factors and does not give the order \(n^2+1/\mu\) itself. Instead of controlling the evolving set after it has covered the giant cluster, we compare two walkers at a deterministic time. Once the evolving set of the first walker covers most of the giant cluster, the law of that walker stays below \(4/\theta(p)\) times the uniform measure at all later times, because the quenched transition kernels are doubly stochastic. A walker with such a density bound lies in the giant cluster with probability at least an inverse polylogarithm at all times of a long window simultaneously, for typical environments; we prove this with differential inequalities for the mass at bounded closed-edge distance from the giant cluster and Freedman's inequality for martingales. At the time when the evolving set of the second walker covers most of the giant cluster, the two laws overlap substantially; a common kernel carries this overlap to a deterministic time, and the round argument of Peres, Sousi and Steif finishes the proof.
\end{abstract}
\section{Introduction}\label{sec:intro}

Random walk on dynamical percolation is a simple model of a walker on a network whose edges appear and disappear over time. It was introduced by Peres, Stauffer and Steif \cite{pss15}, on the basis of the dynamical percolation process of H\"aggstr\"om, Peres and Steif \cite{hps97}. On the torus, the walk mixes in time of order \(n^2/\mu\) in the subcritical regime \cite{pss15}, and the order \(n^2+1/\mu\) is expected in the supercritical regime. Peres, Sousi and Steif \cite{pss20} proved a quenched upper bound of this order, up to a polylogarithmic factor, when the density \(\theta(p)\) of the infinite cluster exceeds \(1/2\). We remove this assumption.

\subsection{The model}

Let \(d\ge2\) and \(n\ge3\). Let \(V=\Z_n^d\) be the discrete torus, with \(|V|=n^d\), and let \(E\) be its set of nearest-neighbour edges, with \(|E|=dn^d\). Fix \(p\in(0,1)\) and a refresh rate \(\mu=\mu_n\in(0,1/2]\). In \emph{dynamical percolation} \((\eta_t)_{t\ge0}\) on \(\Z_n^d\), every edge carries an independent Poisson clock of rate \(\mu\); when the clock of an edge rings, the state of the edge is replaced by an independent Bernoulli\((p)\) variable (\(1\) means open). The product measure \(\pi_p\) on \(\{0,1\}^E\) is stationary. We write \(\PP_{\eta_0}\) for the law of the environment started from \(\eta_0\).

Given an environment path \(\eta=(\eta_t)_{t\ge0}\), the walker \(X\) moves as follows: at the rings of a rate-one Poisson clock it chooses one of the \(2d\) edges incident to its position uniformly at random and crosses it if the edge is open at that moment. We write \(P^\eta_x\) for the quenched law of \(X\) started from \(x\), and \(\pi\) for the uniform distribution on \(V\). For fixed \(\eta\), \(X\) is a time-inhomogeneous Markov chain for which \(\pi\) is stationary \cite[p.~1]{pss20}, and its quenched mixing time is
\[
 \tmix(\varepsilon,\eta)=\max_{x\in V}\,\min\bigl\{t\ge0:\TV{P^\eta_x(X_t\in\cdot)-\pi}\le\varepsilon\bigr\}.
\]
The pair \((X_t,\eta_t)\) is a Markov process with stationary distribution \(\pi\times\pi_p\), while \(X\) alone is not Markov.

Let \(p_c=p_c(\Z^d)\) be the critical probability of bond percolation on \(\Z^d\) and \(\theta(p)\) the probability that the origin lies in an infinite open cluster.

\subsection{Main result}

\begin{theorem}\label{thm:main}
Let \(d\ge2\), \(p\in(p_c(\Z^d),1)\) and \(\mu=\mu_n\in(0,1/2]\). There is \(a=a(d,p)>0\) such that, for all \(n\) sufficiently large,
\begin{equation}\label{eq:main}
 \sup_{\eta_0}\ \PP_{\eta_0}\Bigl(\eta:\ \tmix\bigl(n^{-3d},\eta\bigr)\ge(\log n)^a\Bigl(n^2+\frac1\mu\Bigr)\Bigr)\le\frac1{n^d}.
\end{equation}
One can take \(a=16d+55+3dK\), where \(K=K(d,p)\) is the integer of Lemma~\ref{lem:nice}.
\end{theorem}

This is \cite[Theorem~1.3]{pss20} with the hypothesis \(\theta(p)>1/2\) removed, in the same form and with the same quantifiers; the exponent \(a\) depends only on \(d\) and \(p\), not on the sequence \((\mu_n)\). Several comments are in order.

\begin{enumerate}
\item \emph{Polylogarithmic factors.} Theorem~\ref{thm:main} is an upper bound up to a polylogarithmic factor. It does not give the conjectured order \(n^2+1/\mu\) (see \S\ref{sec:context}), which to our knowledge remains open for every \(p\in(p_c,1)\), including \(\theta(p)>1/2\). Our exponent \(a\) is larger than the one that the proof in \cite{pss20} gives for \(\theta(p)>1/2\); we have not tried to optimise it.
\item \emph{Annealed bound.} For every \(\eta\) the total-variation distance \(\TV{P^\eta_x(X_t\in\cdot)-\pi}\) is non-increasing in \(t\), since \(\pi\) is stationary for every quenched transition kernel. Averaging over the environment, Theorem~\ref{thm:main} therefore bounds the mixing time of the walker averaged over the environment, and as in \cite{pss20} the quenched bound implies the annealed one.
\item \emph{Lower bound.} Peres, Stauffer and Steif proved, for every \(p\), a lower bound of order \(n^2\) on the annealed mixing time of the walker started from a fixed vertex with \(\eta_0\sim\pi_p\), and a lower bound of order \(1/\mu\) when the precision \(\varepsilon\) is smaller than \(1-\theta(p)\) \cite[Theorem~1.7]{pss15}. If \(\tmix(\varepsilon/2,\eta)\le t\) on a set of environments of probability at least \(1-\varepsilon/2\), then by the monotonicity in item~2 the annealed law of \(X_t\) is \(\varepsilon\)-close to \(\pi\). Hence, for fixed \(\varepsilon<1-\theta(p)\), the quenched mixing time \(\tmix(\varepsilon/2,\eta)\) exceeds \(c(n^2+1/\mu)\) with probability at least \(\varepsilon/2\), for some \(c=c(d,p,\varepsilon)>0\). So the order \(n^2+1/\mu\) in Theorem~\ref{thm:main} cannot be lowered; only the factor \((\log n)^a\) may be superfluous.
\end{enumerate}

\subsection{Context}\label{sec:context}

Peres, Stauffer and Steif \cite{pss15} proved that in the subcritical regime \(p<p_c\) the mixing time of the full system and of the walker on \(\Z_n^d\) is of order \(n^2/\mu\) \cite[Theorem~1.2]{pss15}. They also proved the lower bounds just recalled and wrote that heuristics suggest that \(1/\mu+n^2\) is the correct order in the supercritical case \cite[p.~4]{pss15}; Peres, Sousi and Steif refer to this as a conjecture \cite[Abstract]{pss20}. In \cite{pss18} Peres, Sousi and Steif proved, for every \(p\in(0,1)\), that \(\tmix(\varepsilon,x,\eta)\le Cn^2\log(1/\varepsilon)/\mu^4\) outside an event of environments of probability at most \(\varepsilon\), with \(\tmix(\varepsilon,x,\eta)\) the mixing time from the starting point \(x\) (recalled as \cite[Theorem~1.2]{pss20}).

For the supercritical regime, Peres, Sousi and Steif \cite{pss20} proved Theorem~\ref{thm:main} under the extra assumption \(\theta(p)>1/2\) \cite[Theorem~1.3]{pss20}. For every \(p>p_c\) they proved the same order of bound for \(t_{\mathrm{stop}}(\varepsilon,\eta)\), the smallest expected value, maximised over starting points, of a randomised stopping time \(T\) at which \(\TV{P^\eta_x(X_T\in\cdot)-\pi}\le\varepsilon\) \cite[Theorem~1.6]{pss20}, and a bound on exit times from balls for the walk on dynamical percolation on \(\Z^d\) \cite[Corollary~1.7]{pss20}. Hermon and Sousi \cite{hs20} compared hitting and mixing times, spectral gaps and log-Sobolev constants of the walk with those of simple random walk on the underlying graph, for general graphs; on the torus they recover the results of \cite{pss15} and extend them to the critical case. Gu, Jiang, Peres, Shi, Wu and Yang \cite{gjpswy24} studied the mean squared displacement on \(\Z^d\) and proved that it is at least of order \(t\), uniformly in \(\mu\), in the supercritical regime.

Lelli and Stauffer \cite{ls24} studied the walk on a dynamical random-cluster model. Recalling \cite{pss20}, they note that the bound there holds ``for \(p\) large enough'' \cite[p.~4]{ls24}, that the order \(n^2+1/\mu\) is expected in the whole supercritical regime, and write: ``This remains an interesting open problem'' \cite[p.~4]{ls24}. Theorem~\ref{thm:main} extends the quenched upper bound of \cite{pss20} to the whole supercritical regime of bond percolation, up to polylogarithmic factors. The sharp order is not addressed.

\subsection{Where \texorpdfstring{\(\theta(p)>1/2\)}{theta(p)>1/2} enters, and the route taken here}\label{sec:route}

The proof in \cite{pss20} observes the walk at integer times and runs the Doob transform \((S_t)\) of the evolving-set process of Morris and Peres \cite{mp05}, coupled with the walk by the coupling of Diaconis and Fill \cite{df90} so that, given \(S_0,\dots,S_t\), the walk at time \(t\) is uniform on \(S_t\) (\cite[Theorem~2.2]{pss20}). The evolving set grows quickly at times when a substantial part of it lies in the giant cluster, by the isoperimetric inequality for the giant cluster due to Pete \cite{pete08}. Using a bound on the time the walk needs to hit the giant cluster, Peres, Sousi and Steif show that the evolving set covers a \((1-\delta)\)-fraction of the giant cluster \(G_t\) at a stopping time \(\tau_\delta\) that is at most \((\log n)^{16d+47}(n^2+1/\mu)\) with high probability \cite[Proposition~6.6]{pss20}. At that time the walk is uniform on a set of at least \((1-\delta)^2\theta(p)n^d\) vertices. If \(\theta(p)>1/2\) this set has more than half of the vertices, so the law of the walk at time \(\tau_\delta\), and hence at the deterministic time \((\log n)^{16d+47}(n^2+1/\mu)\), is at total-variation distance less than \(1/2\) from \(\pi\) (\cite[Lemma~6.8 and (6.14)]{pss20}). A round argument then gives mixing \cite[Lemma~6.10]{pss20}. If \(\theta(p)\le1/2\), being uniform on most of the giant cluster says nothing of this kind.

We never compare the law at the covering time with \(\pi\). Instead we compare two walkers, started from arbitrary vertices \(x\) and \(y\), with each other, and we use the covering in two different ways.
\begin{enumerate}
\item \emph{A density bound (Lemma~\ref{lem:density}).} At its covering time the first walker is uniform on at least \(\theta n^d/4\) vertices, so its law is at most \((4/\theta)\pi\) there. Every quenched kernel is doubly stochastic, because in a fixed configuration the jump rates are symmetric; hence the law stays below \((4/\theta)\pi\) at all later times.
\item \emph{Occupation of the giant cluster at all times (Proposition~\ref{prop:occupation}).} A walker whose law is at most \((4/\theta)\pi\) lies in the giant cluster with probability at least \(\kappa_n\asymp(\log n)^{-dK}\) at every time \(t\) in a long interval, simultaneously, for typical environments. This is the main new step. We sort vertices into levels: the level of \(w\) is the least number of closed edges on a path from \(w\) to the giant cluster. Levels are constant on open clusters, so the walk never moves mass between levels; only refreshes do. A refresh of a single edge changes the level sets only within distance \(O(\log n)\) of that edge, so under the density bound it moves at most \(O((\log n)^d n^{-d})\) of mass. The masses at levels at most \(k\) then obey differential inequalities in which the walk is absent: mass at level \(k+1\) drops to level \(k\) at rate at least of order \(\mu p\), mass at level at most \(k\) leaves at rate at most of order \(\mu(\log n)^d\), and the density bound puts mass at least \(1/2\) at bounded level. Freedman's inequality \cite{fre75} shows that the martingale noise, of order \(n^{-d/2}\) up to polylogarithmic factors, does not spoil these inequalities.
\item \emph{Overlap at a deterministic time (Proposition~\ref{prop:overlap}).} The second walker's evolving set covers a \((1-\delta_n)\)-fraction of the giant cluster at a stopping time \(u\), with \(\delta_n\ll\kappa_n\). There the second walker is uniform on a set containing most of the giant cluster, and the first walker has mass at least \(\kappa_n\) in the giant cluster with density at most \(4/\theta\); so the two laws overlap by at least \(\theta\kappa_n/8\). Both walkers then evolve with the same kernel up to a deterministic time \(R\), and the overlap can only increase. Since \(u\) is random and unknown, the occupation bound is needed at all times at once; a bound on \(P(X_t\in G_t)\) at each fixed time, averaged over the environment, would not suffice.
\item \emph{Rounds (Lemma~\ref{lem:rounds}).} The round argument of \cite[Lemma~6.10]{pss20}, run with an overlap \(q_n\asymp(\log n)^{-dK-1}\) that tends to zero and with \(O(\log n/q_n)\) rounds, gives Theorem~\ref{thm:main}.
\end{enumerate}
To make \(\delta_n\) small we rerun \cite[Proposition~6.6]{pss20} with \(\delta=\delta_n=(\log n)^{-dK-2}\) (Proposition~\ref{prop:cover}); the only cost is a factor \(\delta_n\) in the isoperimetric profile. No splitting into regimes of \(\mu\) is needed beyond the case \(1/\mu\le(\log n)^{d+2}\), which follows from \cite{pss18} as in \cite[Remark~1.4]{pss20}.

\subsection{Inputs and credits}

The proof relies on the following earlier work.
\begin{itemize}
\item \emph{Peres, Sousi and Steif \cite{pss20}.} The overall strategy, the time discretisation, the analysis of good and excellent times \cite[\S5]{pss20}, the drift of the evolving set \cite[\S6.1]{pss20}, the round argument \cite[Lemma~6.10]{pss20}, and the percolation estimates \cite[\S3]{pss20} are theirs. We use them as stated, except where a modification is listed explicitly (Proposition~\ref{prop:cover} and Lemma~\ref{lem:rounds}). We cite \cite{pss20} by the numbering of its arXiv version 1707.07632v1.
\item \emph{Peres, Stauffer and Steif \cite{pss15}.} The model, the subcritical theory, and the lower bounds and the expected order \(n^2+1/\mu\) in the supercritical regime.
\item \emph{Pete's isoperimetric bound \cite{pete08}.} The growth of the evolving set rests on the isoperimetric profile of the giant cluster \cite[Corollary~1.4]{pete08}, in the form \cite[Theorem~6.1 and Corollary~6.3]{pss20} with failure probability at most \(n^{-c'}\) for any \(c'>0\). Pete states only that the probability of the isoperimetric event tends to one; the polynomial rate is \cite[Remark~6.2]{pss20}, which notes that it follows from a close inspection of Pete's proof. Theorem~\ref{thm:main}, like \cite[Theorems~1.3 and~1.6]{pss20}, relies on this polynomial rate. Mathieu and Remy \cite{mr04} obtained related isoperimetric results.
\item \emph{Evolving sets.} The evolving-set process and its Doob transform are due to Morris and Peres \cite{mp05}, including the drift lemma \cite[Lemma~11]{mp05} that drives the growth estimate; the coupling of the chain with the Doob transform is due to Diaconis and Fill \cite{df90}, and its time-inhomogeneous form is \cite[Theorem~2.2]{pss20}.
\item \emph{Martingale inequalities.} We use Freedman's inequality \cite[Theorem~(1.6)]{fre75} in the form stated by Tropp \cite[Theorem~1.1]{tro11}, and Hoeffding's inequality \cite{hoe63}.
\item \emph{Percolation.} The percolation estimates of \cite[\S3]{pss20} that we use rest on the Grimmett--Marstrand theorem \cite{gm90} and on standard results in Grimmett's monograph \cite{gri99}.
\end{itemize}
The new parts are the density bound (Lemma~\ref{lem:density}), the occupation bound (Proposition~\ref{prop:occupation}) with the level sets of \S\ref{sec:levels}, the mesoscopic density bound for the giant cluster (Lemma~\ref{lem:P2}), the overlap argument (Proposition~\ref{prop:overlap}), and the adaptations in Proposition~\ref{prop:cover} and Lemma~\ref{lem:rounds}.

\subsection{Organisation}

Section~\ref{sec:prelim} fixes notation and recalls the evolving-set coupling. Section~\ref{sec:perc} collects percolation inputs and introduces levels. Section~\ref{sec:density} proves the density bound and Section~\ref{sec:occupation} the occupation bound. Section~\ref{sec:cover} adapts the covering estimate of \cite{pss20}. Section~\ref{sec:overlap} proves the overlap bound, and Section~\ref{sec:proof} completes the proof of Theorem~\ref{thm:main}. Section~\ref{sec:remarks} contains remarks.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}

Throughout, \(d\ge2\) and \(p\in(p_c(\Z^d),1)\) are fixed, and \(\theta=\theta(p)>0\). Constants such as \(c_*,K,c_1,c_2,\dots\) depend only on \(d\) and \(p\) unless stated otherwise, and ``for \(n\) large'' means for \(n\ge n_0\), where \(n_0\) depends on \(d\), \(p\) and the constants fixed before, in the same sense as in \cite{pss20}. We write \(\log\) for the natural logarithm.

On the torus \(V=\Z_n^d\), \(\dist_\infty\) and \(\dist_1\) are the \(\ell^\infty\) and \(\ell^1\) distances, and \(\diam\) is the \(\ell^\infty\)-diameter. For an edge \(e=\{u,v\}\) we put \(\dist_\infty(w,e)=\min\{\dist_\infty(w,u),\dist_\infty(w,v)\}\). For a configuration \(\omega\in\{0,1\}^E\), the open clusters of \(\omega\) are the connected components of the graph \((V,\{e:\omega(e)=1\})\), and \(G(\omega)\) is a largest open cluster, ties being broken by a fixed rule. We write \(G_t=G(\eta_t)\). For \(e\in E\), \(\omega\cup e\), \(\omega\setminus e\) and \(\omega^{\oplus e}\) denote \(\omega\) with \(e\) set open, set closed, and flipped. For a set \(A\subseteq V\) and a configuration \(\omega\), \(\partial_\omega A\) is the set of \(\omega\)-open edges with exactly one endpoint in \(A\).

Measures on \(V\) are row vectors; inequalities between measures are pointwise. For \(S\subseteq V\) nonempty, \(U_S\) is the uniform distribution on \(S\).

\subsection{The environment}

Superposing the clocks of the edges, the environment is driven by a Poisson process of rate \(\mu|E|\) of \emph{refresh events}. At each event an independent uniform edge \(e\) and an independent Bernoulli\((p)\) variable \(o\) are drawn, and \(\eta(e)\) is set to \(o\); events that do not change the state are kept. Between events \(\eta\) is constant. The sequence of configurations at successive events is a Markov chain that is independent of the event times; if \(\eta_0\sim\pi_p\) it is stationary. Let \(\cF_t=\sigma(\eta_u:u\le t)\). By the Markov property, given \(\cF_s\) the shifted environment \((\eta_{s+t})_{t\ge0}\) has law \(\PP_{\eta_s}\).

We use two elementary facts repeatedly. First, if \(N\) is Poisson with mean \(\lambda\) and \(y\ge0\), then
\begin{equation}\label{eq:poisson}
 \PP(N\ge3\lambda+y)\le e^{-\lambda}\Bigl(\frac{e\lambda}{3\lambda+y}\Bigr)^{3\lambda+y}\le\Bigl(\frac e3\Bigr)^{3\lambda+y}\le e^{-(\ln3-1)y}.
\end{equation}
Second, the following burn-in coupling.

\begin{lemma}\label{lem:burnin}
Let \(B_n=\lceil 11d\log n/\mu\rceil\), and let \(\mathsf E_1\) be the event that every edge has a refresh event in \([0,B_n]\). Then \(\PP_{\eta_0}(\mathsf E_1^c)\le dn^{-10d}\) for every \(\eta_0\). Let \(\eta'\) be driven by the same refresh events and marks as \(\eta\), but started from an independent \(\eta'_0\sim\pi_p\). Then \(\eta'\) is stationary, \(\eta_t=\eta'_t\) for all \(t\ge B_n\) on \(\mathsf E_1\), and for every \(0\le s\le s'\), every \(m\in\N\) and every \(\mathcal B\subseteq\{0,1\}^E\),
\begin{equation}\label{eq:burnin}
 \PP\bigl(\eta'_t\in\mathcal B\text{ for some }t\in[s,s']\bigr)\le(m+1)\,\pi_p(\mathcal B)+\PP(N_{s,s'}>m),
\end{equation}
where \(N_{s,s'}\) is the number of refresh events in \((s,s']\), a Poisson variable with mean \(\mu|E|(s'-s)\).
\end{lemma}

\begin{proof}
A given edge has no refresh in \([0,B_n]\) with probability \(e^{-\mu B_n}\le n^{-11d}\); a union over the \(dn^d\) edges gives the first claim. An edge that has refreshed has the same state in \(\eta\) and \(\eta'\) from then on, which gives the second. The configurations of \(\eta'\) at successive events form a stationary Markov chain independent of the event times, so given the event times, the configuration \(\eta'_s\) and the configurations at the first \(m\) events in \((s,s']\) are each \(\pi_p\)-distributed; a union bound gives \eqref{eq:burnin}.
\end{proof}

\subsection{Quenched kernels}

For a fixed environment \(\eta\) and \(s\le t\) let \(P^\eta_{s,t}(x,y)=P^\eta(X_t=y\mid X_s=x)\). In a fixed configuration \(\omega\) the walk has generator \(\mathcal L_\omega f(x)=(2d)^{-1}\sum_{y}\omega(\{x,y\})(f(y)-f(x))\), the sum running over the neighbours of \(x\); its matrix is symmetric. A bounded time interval contains finitely many refresh events almost surely, so \(P^\eta_{s,t}\) is a finite product of matrices \(e^{(t_j-t_{j-1})\mathcal L_{\omega_j}}\), each symmetric and stochastic, hence doubly stochastic. So \(\pi P^\eta_{s,t}=\pi\), and:
\begin{itemize}
\item[(DS1)] if \(\nu\) is a measure with \(\nu\le c\,\pi\), then \(\nu P^\eta_{s,t}\le c\,\pi\);
\item[(DS2)] if \(\eta_u=\omega\) for all \(u\in[s,t)\), then \(\nu P^\eta_{s,t}(A)=\nu(A)\) for every union \(A\) of open clusters of \(\omega\), since the walk only crosses \(\omega\)-open edges.
\end{itemize}
We write \(\varrho^x_t=P^\eta_x(X_t\in\cdot)=P^\eta_{0,t}(x,\cdot)\) for the quenched law of the walk at time \(t\). Since \(\TV{\varrho^x_t-\pi}=\TV{(\varrho^x_s-\pi)P^\eta_{s,t}}\le\TV{\varrho^x_s-\pi}\) for \(s\le t\), the quenched distance to \(\pi\) is non-increasing in time.

\subsection{Overlaps}

For measures \(\alpha,\beta\) on \(V\) of total mass at most one, let \(\ov(\alpha,\beta)=\sum_w\min(\alpha(w),\beta(w))\). For probability measures \(\TV{\alpha-\beta}=1-\ov(\alpha,\beta)\). We use three facts.
\begin{itemize}
\item[(O1)] \(\ov(\alpha P,\beta P)\ge\ov(\alpha,\beta)\) for every stochastic matrix \(P\), because \(\min(\alpha P,\beta P)\ge\min(\alpha,\beta)P\) pointwise and \(P\) preserves mass.
\item[(O2)] \(\ov(\alpha,\sum_i\lambda_i\beta_i)\ge\sum_i\lambda_i\ov(\alpha,\beta_i)\) if \(\lambda_i\ge0\) and \(\sum_i\lambda_i\le1\), because \(\sum_i\lambda_i\min(a,b_i)\le\min(a,\sum_i\lambda_ib_i)\) for \(a,b_i\ge0\).
\item[(O3)] \(\ov\) is non-decreasing in each argument.
\end{itemize}

\subsection{Evolving sets and the Diaconis--Fill coupling}\label{sec:evolving}

Following \cite[\S5]{pss20}, we observe the walk at integer times. For fixed \(\eta\) this is a time-inhomogeneous Markov chain with transition matrices \(p^\eta_t=P^\eta_{t-1,t}\), \(t\in\N\), which are doubly stochastic, so \(\pi\) is stationary for the chain in the sense of \cite[\S2]{pss20}. Let \((S_t)\) be the Doob transform of the associated evolving-set process of Morris and Peres \cite{mp05}, in the time-inhomogeneous form of \cite[\S2]{pss20}.

For an integer \(s\ge0\) and \(w\in V\), let \(\Ph^\eta_{s,w}\) be the law of the coupling of \cite[Theorem~2.2]{pss20}, due to Diaconis and Fill \cite{df90}, of the chain \((X_t)_{t\in s+\N}\) with kernels \(p^\eta_{s+1},p^\eta_{s+2},\dots\) started from \(X_s=w\), and of \((S_t)_{t\in s+\N}\) started from \(S_s=\{w\}\). We use three properties.
\begin{itemize}
\item[(C1)] Under \(\Ph^\eta_{s,w}\), \((X_t)_{t\in s+\N}\) has the law of the walk observed at integer times, started at time \(s\) from \(w\).
\item[(C2)] For \(t\in s+\N\) and \(z\in V\), \(\Ph^\eta_{s,w}(X_t=z\mid S_s,\dots,S_t)=\one(z\in S_t)/|S_t|\) \cite[Theorem~2.2]{pss20}.
\item[(C3)] The coupling is Markovian and, given the joint past, \(X\) moves by its own kernel: for integers \(s\le t\le t'\), \(\Ph^\eta_{s,w}(X_{t'}=z\mid(X_u,S_u)_{s\le u\le t})=P^\eta_{t,t'}(X_t,z)\). Peres, Sousi and Steif use the same property in the proof of \cite[Lemma~6.8]{pss20}, as the strong Markov property at a stopping time of the evolving set.
\end{itemize}
For \(\delta\in(0,1)\) let
\begin{equation}\label{eq:taudelta}
 \tau^{(s,w)}_\delta=\inf\bigl\{t\in s+\N:\ |S_t\cap G_t|\ge(1-\delta)|G_t|\bigr\},
\end{equation}
which is \cite[(6.2)]{pss20} for the evolving set started at time \(s\). It is a stopping time for \((S_t)\). We write \(\tau_\delta\) when \((s,w)\) is clear. Conditions (C2) and (C3) give the following decomposition, as in the proof of \cite[Lemma~6.8]{pss20}.

\begin{lemma}\label{lem:decomp}
For every environment \(\eta\), \(\delta\in(0,1)\), \(w\in V\) and integers \(s\le r\),
\[
 \Ph^\eta_{s,w}\bigl(X_r\in\cdot,\ \tau_\delta\le r\bigr)=\sum_{u=s}^{r}\sum_{S\subseteq V}\Ph^\eta_{s,w}\bigl(\tau_\delta=u,\ S_u=S\bigr)\,U_SP^\eta_{u,r}.
\]
\end{lemma}

\begin{proof}
Fix \(u\in[s,r]\), \(S\) and \(y,z\in V\). The event \(\{X_u=y,\tau_\delta=u,S_u=S\}\) is determined by \((X_v,S_v)_{v\le u}\), so by (C3) \(\Ph^\eta_{s,w}(X_r=z,X_u=y,\tau_\delta=u,S_u=S)=\Ph^\eta_{s,w}(X_u=y,\tau_\delta=u,S_u=S)\,P^\eta_{u,r}(y,z)\). The event \(\{\tau_\delta=u,S_u=S\}\) is determined by \(S_s,\dots,S_u\), so by (C2) \(\Ph^\eta_{s,w}(X_u=y,\tau_\delta=u,S_u=S)=\Ph^\eta_{s,w}(\tau_\delta=u,S_u=S)\,U_S(y)\). Summing over \(y\), \(S\) and \(u\) gives the claim.
\end{proof}

\section{Percolation inputs and levels}\label{sec:perc}

\subsection{Nice configurations}

\begin{definition}\label{def:nice}
Let \(c_*>0\) and \(K\in\N\). A configuration \(\omega\in\{0,1\}^E\) is \emph{nice} if
\begin{itemize}
\item[(a)] \(\theta n^d/2<|G(\omega)|<3\theta n^d/2\), and
\item[(b)] every open cluster of \(\omega\) other than \(G(\omega)\) has \(\ell^\infty\)-diameter at most \(c_*\log n\).
\end{itemize}
It is \emph{very nice} if \(\omega\) and all the configurations \(\omega^{\oplus e}\), \(e\in E\), are nice, and moreover
\begin{itemize}
\item[(c)] \(|\{w\in V:\dist_1(w,G(\omega))>K\}|\le(\theta/16)\,n^d\).
\end{itemize}
\end{definition}

For \(n\) large, (b) implies that every open cluster other than \(G(\omega)\) has at most \((c_*\log n+1)^d<\theta n^d/2\) vertices; in particular a nice configuration has a unique largest cluster. We use this without comment.

\begin{lemma}\label{lem:nice}
There is \(K=K(d,p)\in\N\), and for every \(A>0\) there is \(c_*=c_*(d,p,A)\), such that for \(n\) large \(\pi_p(\omega\text{ is not very nice})\le n^{-A}\).
\end{lemma}

\begin{proof}
\emph{(a).} By \cite[Lemma~3.1]{pss20}, applied to the whole torus as the deterministic set (so \(\alpha=1\)) and with \(\varepsilon=\theta/4\), we have \(\pi_p\bigl(|G(\omega)|\notin[3\theta n^d/4,5\theta n^d/4]\bigr)\le c^{-1}\exp(-cn^{d/(d+1)})\); the closed interval lies inside the open interval in (a).

\emph{(b).} Let \(C_1,C_2,\dots\) be the open clusters in decreasing order of size. By \cite[Proposition~3.3]{pss20} there is \(c>0\) such that for all \(r\) and \(n\), \(\pi_p(\exists i\ge2:\diam(C_i)\ge r)\le n^de^{-cr}+\exp(-cn^{d/(d+1)})\). Every usual notion of diameter dominates the \(\ell^\infty\)-diameter, so the bound holds for the \(\ell^\infty\)-diameter. We take \(r=c_*\log n\) with \(c\,c_*\ge A+2d+2\). On the event in (a), a second cluster of size \(|G(\omega)|\) would have diameter larger than \(c_*\log n\), so off the two exceptional events \(G(\omega)=C_1\) and (b) holds. Hence \(\pi_p(\omega\text{ not nice})\le n^{-A-d-1}\) for \(n\) large.

\emph{One-edge changes.} For every event \(\mathcal B\) and edge \(e\), \(\pi_p(\omega^{\oplus e}\in\mathcal B)\le\pi_p(\mathcal B)/\min(p,1-p)\), since flipping one edge changes the weight of a configuration by a factor \(p/(1-p)\) or \((1-p)/p\). A union over the \(dn^d\) edges gives \(\pi_p(\omega^{\oplus e}\text{ is not nice for some }e)\le dn^{-A-1}/\min(p,1-p)\le n^{-A}/3\) for \(n\) large.

\emph{(c).} This is Lemma~\ref{lem:P2} below with \(\varepsilon=\theta/16\), which fixes \(K\) independently of \(A\).
\end{proof}

The following lemma is a routine consequence of the proof of \cite[Lemma~3.1]{pss20}.

\begin{lemma}\label{lem:P2}
For every \(\varepsilon>0\) there is \(K\in\N\), depending on \(d,p,\varepsilon\), such that for every \(A>0\) and \(n\) large,
\[
 \pi_p\bigl(|\{w\in V:\dist_1(w,G(\omega))>K\}|>\varepsilon n^d\bigr)\le n^{-A}.
\]
\end{lemma}

\begin{proof}
We use the objects of the proof of \cite[Lemma~3.1]{pss20}. Let \(\beta=d/(d+1)\). For \(x\in V\), let \(B(x,r)\) be the box of side length \(r\) centred at \(x\) and \(\mathcal A(x)\) the event that \(x\) is joined by an open path to the inner vertex boundary of \(B(x,n^\beta)\). Equation \cite[(3.8)]{pss20} states that
\[
 \PP\bigl(\exists x\in B(0,(1-\delta)n):\ \mathcal A(x)\cap\{x\notin G\}\bigr)\lesssim\exp\bigl(-cn^{d/(d+1)}\bigr),
\]
for a \(\delta\in(0,1)\) chosen there with \((1+\theta-\tilde\varepsilon)(1-\delta)^d>1\) for some \(\tilde\varepsilon\in(0,\theta)\); in particular \((1-\delta)^d>1/2\), so \(\delta<1/2\). The proof of \cite[(3.8)]{pss20} uses only estimates that are invariant under translations of the torus, so the same bound holds for the box \(B(z,(1-\delta)n)\) centred at any \(z\in V\). Identify \(V\) with \(\{0,\dots,n-1\}^d\). Since \(\delta<1/2\), every vertex lies in one of the \(2^d\) boxes \(B(z,(1-\delta)n)\) with \(z\in\{0,\lfloor n/2\rfloor\}^d\): in each coordinate, the box centred at \(0\) misses only an interval of length about \(\delta n\) around \(n/2\), and the box centred at \(\lfloor n/2\rfloor\) only one around \(0\). Hence
\begin{equation}\label{eq:P2-1}
 \PP\bigl(\exists x\in V:\ \mathcal A(x)\text{ holds and }x\notin G\bigr)\lesssim\exp\bigl(-cn^{d/(d+1)}\bigr).
\end{equation}

Fix \(L\in\N\). For \(z\in L\Z^d\cap[0,n-L]^d\) let \(Q_z=z+\{0,\dots,L-1\}^d\) and \(\mathcal E_z=\{\exists x\in Q_z:\mathcal A(x)\}\). Under the standard coupling of bond percolation on the torus with bond percolation on \(\Z^d\) inside boxes of side less than \(n\) (used in \cite[(3.3)]{pss20}), a vertex in the infinite cluster \(C_\infty\) of \(\Z^d\) satisfies \(\mathcal A(x)\). Hence \(\PP(\mathcal E_z^c)\le\varepsilon_L:=\PP_p(C_\infty\cap\{0,\dots,L-1\}^d=\emptyset)\). By translation invariance \(\varepsilon_L\) equals the same probability for a box of side \(L\) centred near the origin; these boxes increase to \(\Z^d\) and \(C_\infty\neq\emptyset\) almost surely for \(p>p_c\) \cite{gri99}, so \(\varepsilon_L\to0\) as \(L\to\infty\). The event \(\mathcal E_z\) depends only on edges within \(\ell^\infty\)-distance \(n^\beta+L\) of \(z\).

Let \(s=\lceil(2n^\beta+4L)/L\rceil\). Split the indices \(z\) into \(s^d\) classes according to \(z/L\bmod s\), and delete the indices with some coordinate larger than \(n-2n^\beta-5L\). Two remaining indices \(z\neq z'\) of the same class differ in some coordinate \(i\) by an amount between \(sL\ge2n^\beta+4L\) and \(n-2n^\beta-5L\), so their torus distance is at least \(2n^\beta+4L\), and their events depend on disjoint sets of edges. So within a class the events \(\mathcal E_z\) are independent, and each class contains at least \(c\,n^{d(1-\beta)}=c\,n^{d/(d+1)}\) remaining indices. By Hoeffding's inequality \cite{hoe63} and a union over the classes, with probability at least \(1-n^d\exp(-c'\varepsilon^2n^{d/(d+1)})\) every class has at most a fraction \(\varepsilon_L+\varepsilon/3\) of indices with \(\mathcal E_z^c\); then at most \((\varepsilon_L+\varepsilon/3)(n/L)^d\) remaining indices have \(\mathcal E_z^c\).

Off the event in \eqref{eq:P2-1}, if \(\mathcal E_z\) holds then some \(x\in Q_z\) lies in \(G\), and every \(w\in Q_z\) satisfies \(\dist_1(w,G)\le d(L-1)<dL\). The vertices that lie in no box \(Q_z\) with \(z\) remaining and \(\mathcal E_z\) number at most \(L^d(\varepsilon_L+\varepsilon/3)(n/L)^d+O(Ln^{d-1}+n^{d-1+\beta})\). Choose \(L\) with \(\varepsilon_L\le\varepsilon/3\) and put \(K=dL\). Then for \(n\) large at most \(\varepsilon n^d\) vertices have \(\dist_1(w,G)>K\), outside an event of probability at most \(\exp(-c''n^{d/(d+1)})\le n^{-A}\).
\end{proof}

\subsection{Levels}\label{sec:levels}

\begin{definition}\label{def:levels}
For a configuration \(\omega\) and \(w\in V\), the \emph{level} \(\lev_\omega(w)\) is the minimum, over nearest-neighbour paths \(\gamma\) from \(w\) to a vertex of \(G(\omega)\), of the number of \(\omega\)-closed edges of \(\gamma\). For \(k\ge0\) let \(\Lk k\omega=\{w:\lev_\omega(w)\le k\}\) and \(L_{=k}(\omega)=\{w:\lev_\omega(w)=k\}\). In particular \(\Lk0\omega=G(\omega)\).
\end{definition}

Fix \(c_*\) and \(K\) as in Definition~\ref{def:nice}, and put
\[
 r_k=(k+2)(c_*\log n+1)\quad(k\ge0),\qquad D=2d(2r_K+1)^d .
\]
So \(D=O((\log n)^d)\), and \(D\to\infty\) as \(n\to\infty\).

\begin{lemma}\label{lem:levels}
\begin{itemize}
\item[(F1)] \(\lev_\omega\) is constant on every open cluster of \(\omega\); so \(\Lk k\omega\) is a union of open clusters of \(\omega\). Moreover \(\lev_\omega(w)\le\dist_1(w,G(\omega))\).
\item[(F2)] If \(\omega\) and \(\omega\cup e\) are nice, then \(G(\omega)\subseteq G(\omega\cup e)\) and \(\lev_{\omega\cup e}\le\lev_\omega\) pointwise.
\item[(F3)] If \(\omega\) and all the configurations \(\omega\cup e\), \(e\in E\), are nice and \(\lev_\omega(w)=j\ge1\), then there is an \(\omega\)-closed edge \(e\) with \(\lev_{\omega\cup e}(w)\le j-1\).
\item[(F4)] Let \(\omega,\omega'\) be nice and differ only at the edge \(e\), and let \(k\ge0\). If \(\one(w\in\Lk k\omega)\neq\one(w\in\Lk k{\omega'})\), then \(\dist_\infty(w,e)\le r_k\).
\end{itemize}
\end{lemma}

\begin{proof}
\emph{(F1).} Open edges of a path do not count, so vertices joined by an open path have the same level. A shortest path from \(w\) to \(G(\omega)\) has \(\dist_1(w,G(\omega))\) edges, so at most that many closed ones.

\emph{(F2).} \(G(\omega)\) is connected in \(\omega\cup e\), so it lies in one open cluster \(Q\) of \(\omega\cup e\), and \(|Q|\ge|G(\omega)|>\theta n^d/2\). Every open cluster of \(\omega\cup e\) other than \(G(\omega\cup e)\) has fewer than \(\theta n^d/2\) vertices, so \(Q=G(\omega\cup e)\). Opening an edge does not increase the number of closed edges on any path, and the target set has grown.

\emph{(F3).} Take a path attaining \(\lev_\omega(w)\) and let \(e\) be its first closed edge. In \(\omega\cup e\) the path has \(j-1\) closed edges, and it still ends in \(G(\omega)\subseteq G(\omega\cup e)\) by (F2).

\emph{(F4).} By symmetry we may assume that \(e=\{a,b\}\) is closed in \(\omega\) and \(\omega'=\omega\cup e\). By (F2), \(\lev_{\omega'}(w)\le k<\lev_\omega(w)\). Adding \(e\) merges at most two open clusters of \(\omega\), so \(\mathsf D:=G(\omega')\setminus G(\omega)\) is either empty or an open cluster of \(\omega\) other than \(G(\omega)\) that contains an endpoint of \(e\); in the second case \(\diam\mathsf D\le c_*\log n\).

Let \(\gamma\) be a path from \(w\) with at most \(k\) edges that are closed in \(\omega'\) and that ends in \(G(\omega')\), stopped at its first vertex \(u\) in \(G(\omega')\). The vertices of \(\gamma\) before \(u\) lie in open clusters of \(\omega'\) other than \(G(\omega')\), each of \(\ell^\infty\)-diameter at most \(c_*\log n\). The path passes from one open cluster of \(\omega'\) to another only across an \(\omega'\)-closed edge, so these vertices lie in at most \(k+1\) clusters. Hence every vertex \(v\) of \(\gamma\) before \(u\) satisfies \(\dist_\infty(w,v)\le(k+1)c_*\log n+k\), and \(\dist_\infty(w,u)\le(k+1)c_*\log n+k+1\).

If \(u\in G(\omega)\) and \(\gamma\) does not traverse \(e\) before reaching \(u\), then \(\gamma\) has the same closed edges in \(\omega\) as in \(\omega'\) and ends in \(G(\omega)\), so \(\lev_\omega(w)\le k\), a contradiction. So one of the following holds.
\begin{itemize}
\item[(i)] \(\gamma\) traverses \(e\) before reaching \(u\). Then an endpoint \(v\) of \(e\) is a vertex of \(\gamma\) before \(u\), and \(\dist_\infty(w,e)\le(k+1)c_*\log n+k\).
\item[(ii)] \(u\in\mathsf D\). Then \(\dist_\infty(u,e)\le\diam\mathsf D\le c_*\log n\), so \(\dist_\infty(w,e)\le(k+2)c_*\log n+k+1\).
\end{itemize}
In both cases \(\dist_\infty(w,e)\le r_k\).
\end{proof}

For an edge \(e\) let \(\mathsf N_e=\{w\in V:\dist_\infty(w,e)\le r_K\}\). For \(n\) large, \(|\mathsf N_e|\le2(2r_K+1)^d\le D\). An edge \(e\) with \(w\in\mathsf N_e\) has an endpoint in the \(\ell^\infty\)-ball of radius \(r_K\) around \(w\), which contains \((2r_K+1)^d\) vertices, each with \(2d\) incident edges; so every vertex lies in \(\mathsf N_e\) for at most \(D\) edges \(e\). With (F4) and \(r_k\le r_K\) we obtain:

\begin{corollary}\label{cor:local}
If \(\omega\) and \(\omega^{\oplus e}\) are nice and \(0\le k\le K\), then \(\Lk k\omega\,\triangle\,\Lk k{\omega^{\oplus e}}\subseteq\mathsf N_e\). Moreover \(|\mathsf N_e|\le D\) for every \(e\), and every vertex lies in at most \(D\) of the sets \(\mathsf N_e\).
\end{corollary}

\section{A density bound after covering}\label{sec:density}

The first observation is that covering the giant cluster gives a bound on the density of the law of the walk, and that this bound persists.

\begin{lemma}\label{lem:density}
Fix an environment \(\eta\), an integer \(s\ge0\), \(w\in V\), \(\delta\in(0,1/2]\) and an integer \(R_1\ge s\), and assume that \(\eta_t\) is nice for every integer \(t\in[s,R_1]\). Then the measure
\[
 \nu(\cdot):=\Ph^\eta_{s,w}\bigl(X_{R_1}\in\cdot,\ \tau^{(s,w)}_\delta\le R_1\bigr)
\]
has mass \(\Ph^\eta_{s,w}(\tau^{(s,w)}_\delta\le R_1)\) and satisfies \(\nu P^\eta_{R_1,t}\le(4/\theta)\,\pi\) for all \(t\ge R_1\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:decomp}, \(\nu=\sum_{u=s}^{R_1}\sum_S\Ph^\eta_{s,w}(\tau_\delta=u,S_u=S)\,U_SP^\eta_{u,R_1}\), and the weights sum to the mass of \(\nu\). If \(\Ph^\eta_{s,w}(\tau_\delta=u,S_u=S)>0\), then \(|S|\ge|S\cap G_u|\ge(1-\delta)|G_u|\ge\frac12\cdot\frac{\theta n^d}2\), by property (a) of the nice configuration \(\eta_u\) at the integer time \(u\in[s,R_1]\). So \(U_S\le(4/\theta)\pi\), and (DS1) gives \(U_SP^\eta_{u,t}\le(4/\theta)\pi\) for every \(t\ge u\). Since the weights sum to at most one, \(\nu P^\eta_{R_1,t}\le(4/\theta)\pi\).
\end{proof}

The bound \(4/\theta\) does not require \(\theta>1/2\). What it lacks is any information on where the mass sits at later times; the next section supplies the part of that information that we need.

\section{Occupation of the giant cluster at all times}\label{sec:occupation}

Fix \(c_*\) and \(K\) as in Definition~\ref{def:nice}, and let \(r_K\) and \(D\) be as in \S\ref{sec:levels}. Put
\[
 C_0=\frac4\theta,\qquad \kappa_n=\frac12\Bigl(\frac{p}{4(p+(1-p)D)}\Bigr)^K .
\]
Since \(D=O((\log n)^d)\), we have \(\kappa_n\ge(\log n)^{-dK-1}\) for \(n\) large.

\begin{proposition}\label{prop:occupation}
Let \(s_0<s_1\) be deterministic times with \(\mu(s_1-s_0)\le n^3\). Let \(\nu_{s_0}\) be an \(\cF_{s_0}\)-measurable random measure on \(V\) with \(\nu_{s_0}\le C_0\pi\) and \(\nu_{s_0}(V)\ge3/4\), and put \(\nu_t=\nu_{s_0}P^\eta_{s_0,t}\) for \(t\ge s_0\). Let \(\mathfrak B\) be the event that \(\eta_t\) is not very nice for some \(t\in[s_0,s_1]\). Then, for \(n\) large, almost surely
\[
 \PP\Bigl(\mathfrak B^c\cap\bigl\{\nu_t(G_t)<\kappa_n\text{ for some }t\in[s_0+1/\mu,\,s_1]\bigr\}\Bigm|\cF_{s_0}\Bigr)\le\exp\bigl(-n^{d/2}\bigr).
\]
\end{proposition}

The proof uses Freedman's inequality \cite[Theorem~(1.6)]{fre75}, in the following form stated and attributed to Freedman by Tropp \cite[Theorem~1.1]{tro11}.

\begin{lemma}[Freedman]\label{lem:freedman}
Let \((Y_m)_{m\ge0}\) be a real martingale with \(Y_0=0\) with respect to a filtration \((\mathcal H_m)\), whose differences \(\zeta_m=Y_m-Y_{m-1}\) satisfy \(\zeta_m\le\mathsf R\) almost surely, and let \(\mathsf W_m=\sum_{j=1}^m\E[\zeta_j^2\mid\mathcal H_{j-1}]\). Then for all \(t\ge0\) and \(\sigma^2>0\),
\[
 \PP\bigl(\exists m\ge0:\ Y_m\ge t\ \text{and}\ \mathsf W_m\le\sigma^2\bigr)\le\exp\Bigl(-\frac{t^2/2}{\sigma^2+\mathsf Rt/3}\Bigr).
\]
\end{lemma}

Applied under \(\PP(\cdot\mid A)\) for an event \(A\in\mathcal H_0\) of positive probability, the lemma gives the same bound conditionally on \(\mathcal H_0\).

\begin{proof}[Proof of Proposition~\ref{prop:occupation}]
Throughout, \(n\) is large. We write
\[
 h=C_0Dn^{-d},\qquad g_+=\frac p{|E|},\qquad g_-=\frac{(1-p)D}{|E|},\qquad\Lambda=g_++g_-,\qquad W=\lceil1/\Lambda\rceil,\qquad x=\frac{\kappa_n}2.
\]

\emph{Step 0: indexing by refresh events.} Let \(\rho_1<\rho_2<\cdots\) be the refresh events in \((s_0,\infty)\), with marks \((e_i,o_i)\), and put \(\rho_0=s_0\) and \(\omega_i=\eta_{\rho_i}\). Let \(\cG_i=\sigma\bigl(\cF_{s_0},(\rho_j)_{j\ge1},(e_j,o_j)_{j\le i}\bigr)\). Then \((e_{i+1},o_{i+1})\) is independent of \(\cG_i\) and uniform on \(E\times\{0,1\}\) with \(\PP(o_{i+1}=1)=p\). For \(0\le k\le K\) let
\[
 m_k(i)=\nu_{\rho_i}\bigl(\Lk k{\omega_i}\bigr).
\]
On \([\rho_i,\rho_{i+1})\) the configuration is \(\omega_i\), and \(\Lk k{\omega_i}\) is a union of open clusters of \(\omega_i\) by (F1). By (DS2), \(\nu_t(\Lk k{\eta_t})=m_k(i)\) for \(t\in[\rho_i,\rho_{i+1})\), and also \(\nu_{\rho_{i+1}}(\Lk k{\omega_i})=m_k(i)\), since \(P^\eta_{\rho_i,\rho_{i+1}}\) does not depend on the configuration at the single instant \(\rho_{i+1}\). In particular
\begin{equation}\label{eq:occ-m0}
 \nu_t(G_t)=m_0(i)\qquad\text{for }t\in[\rho_i,\rho_{i+1}).
\end{equation}
The measure \(\nu_{\rho_{i+1}}\) depends only on \(\nu_{s_0}\), \(\rho_1,\dots,\rho_{i+1}\) and \(\omega_0,\dots,\omega_i\), so it is \(\cG_i\)-measurable; by (DS1) it is at most \(C_0\pi\), and its mass equals \(\nu_{s_0}(V)\in[3/4,1]\). Let \(\iota\) be the least \(i\ge0\) such that \(\omega_i\) is not very nice; then \(\{i<\iota\}\in\cG_i\).

\emph{Step 1: the top level.} Let \(i<\iota\). By (F1), \(\Lk K{\omega_i}\) contains every vertex within \(\ell^1\)-distance \(K\) of \(G(\omega_i)\), so by property (c) and the density bound,
\[
 m_K(i)\ge\nu_{\rho_i}(V)-C_0n^{-d}\bigl|\{w:\dist_1(w,G(\omega_i))>K\}\bigr|\ge\frac34-\frac4\theta\cdot\frac\theta{16}=\frac12.
\]

\emph{Step 2: the drift.} Let \(i<\iota\), \(0\le k<K\), \(\Delta_k(i)=m_k(i+1)-m_k(i)\), and write \(\nu=\nu_{\rho_{i+1}}\) and \(\omega=\omega_i\). Since \(m_k(i)=\nu(\Lk k\omega)\) and \(m_k(i+1)=\nu(\Lk k{\omega_{i+1}})\), where \(\omega_{i+1}\) is \(\omega\cup e_{i+1}\) or \(\omega\setminus e_{i+1}\) according to \(o_{i+1}\),
\[
 \E[\Delta_k(i)\mid\cG_i]=\frac1{|E|}\sum_{e\in E}\Bigl\{p\bigl[\nu(\Lk k{\omega\cup e})-\nu(\Lk k\omega)\bigr]+(1-p)\bigl[\nu(\Lk k{\omega\setminus e})-\nu(\Lk k\omega)\bigr]\Bigr\}.
\]
Since \(\omega\) is very nice, \(\omega\) and all \(\omega^{\oplus e}\) are nice, and each of \(\omega\cup e\), \(\omega\setminus e\) is \(\omega\) or \(\omega^{\oplus e}\). By (F2), \(\Lk k\omega\subseteq\Lk k{\omega\cup e}\) and \(\Lk k{\omega\setminus e}\subseteq\Lk k\omega\). So the first bracket equals \(\nu(\Lk k{\omega\cup e}\setminus\Lk k\omega)\ge0\), and the second equals \(-\nu(\Lk k\omega\setminus\Lk k{\omega\setminus e})\le0\).

\emph{Gain.} By (F3), every \(w\in L_{=k+1}(\omega)\) belongs to \(\Lk k{\omega\cup e}\setminus\Lk k\omega\) for at least one edge \(e\). So the first brackets sum to at least \(\nu(L_{=k+1}(\omega))=m_{k+1}(i)-m_k(i)\).

\emph{Loss.} By Corollary~\ref{cor:local}, \(\Lk k\omega\setminus\Lk k{\omega\setminus e}\subseteq\Lk k\omega\cap\mathsf N_e\), and every vertex lies in at most \(D\) sets \(\mathsf N_e\). So the second brackets sum to at least \(-D\,\nu(\Lk k\omega)=-D\,m_k(i)\).

Hence, for \(i<\iota\) and \(0\le k<K\),
\begin{equation}\label{eq:drift}
 \E[\Delta_k(i)\mid\cG_i]\ge g_+\bigl(m_{k+1}(i)-m_k(i)\bigr)-g_-\,m_k(i)=g_+m_{k+1}(i)-\Lambda\,m_k(i).
\end{equation}

\emph{Step 3: the noise.} Let \(i<\iota\) and \(0\le k<K\). By Corollary~\ref{cor:local}, \(|\Delta_k(i)|\le\nu(\mathsf N_{e_{i+1}})\le C_0n^{-d}D=h\), and
\[
 \E[\Delta_k(i)^2\mid\cG_i]\le\frac1{|E|}\sum_e\nu(\mathsf N_e)^2\le\frac h{|E|}\sum_e\nu(\mathsf N_e)\le\frac{hD}{|E|},
\]
since every vertex lies in at most \(D\) sets \(\mathsf N_e\) and \(\nu(V)\le1\). Put \(\xi_k(i+1)=\bigl(\Delta_k(i)-\E[\Delta_k(i)\mid\cG_i]\bigr)\one(i<\iota)\). These are martingale differences for \((\cG_i)\), with \(|\xi_k|\le2h\) and conditional variance at most \(hD/|E|\).

Since \(W\le1/\Lambda+1\le|E|/((1-p)D)+1\), over any \(2W\) consecutive indices the conditional variances sum to at most
\[
 v:=\frac{2WhD}{|E|}\le\frac{2h}{1-p}+\frac{2hD}{|E|}\le\frac{3h}{1-p}.
\]
For \(j\ge0\) consider the block of indices \(jW+1,\dots,(j+2)W\) and the martingale \(Y_m=\sum_{l=jW+1}^{jW+m}\xi_k(l)\), \(m\le2W\) (constant afterwards), with respect to \((\cG_{jW+m})_m\). Lemma~\ref{lem:freedman}, applied to \(\pm Y\) with \(\mathsf R=2h\), \(t=x/2\) and \(\sigma^2=v\), conditionally on \(\cG_{jW}\supseteq\cF_{s_0}\), gives, since \(x\le1\) and so \(v+hx/3\le4h/(1-p)\),
\[
 \PP\Bigl(\max_{m\le2W}|Y_m|\ge\frac x2\Bigm|\cG_{jW}\Bigr)\le2\exp\Bigl(-\frac{x^2/8}{v+hx/3}\Bigr)\le2\exp\Bigl(-\frac{(1-p)\kappa_n^2n^d}{128\,C_0D}\Bigr).
\]
Let \(I=\lceil3\mu|E|(s_1-s_0)\rceil+n^d\), and let \(\mathfrak N\) be the event that \(\max_{m\le2W}|\sum_{l=jW+1}^{jW+m}\xi_k(l)|<x/2\) for all \(0\le k<K\) and all \(j\ge0\) with \(jW\le I\). Since \(\mu(s_1-s_0)\le n^3\) and \(W\ge|E|/(p+(1-p)D)\ge dn^d/D\), there are at most \(I/W+1\le n^4\) such blocks. As \(\kappa_n^2n^d/D\ge n^d(\log n)^{-2dK-d-3}\) for \(n\) large,
\[
 \PP(\mathfrak N^c\mid\cF_{s_0})\le2Kn^4\exp\Bigl(-\frac{(1-p)\kappa_n^2n^d}{128\,C_0D}\Bigr)\le\frac12\exp\bigl(-n^{d/2}\bigr).
\]
Two indices \(0\le i<i'\le I\) with \(i'-i\le W\) lie in a common block (take \(j\) with \(jW\le i<(j+1)W\)). So on \(\mathfrak N\),
\begin{equation}\label{eq:noise}
 \Bigl|\sum_{l=i+1}^{i'}\xi_k(l)\Bigr|<x\qquad\text{for all }0\le k<K\text{ and }0\le i<i'\le I\text{ with }i'-i\le W.
\end{equation}

\emph{Step 4: comparison.} Let \(I'=\min(I,\iota-1)\), and define \(c_K=1/2\) and \(c_k=c_{k+1}\,g_+/(4\Lambda)\) for \(k<K\). Then \(c_0=\frac12\bigl(g_+/(4\Lambda)\bigr)^K=\kappa_n\). We claim that on \(\mathfrak N\)
\begin{equation}\label{eq:claim}
 m_k(i)\ge c_k\qquad\text{for all }(K-k)W\le i\le I',\qquad k=K,K-1,\dots,0.
\end{equation}
For \(k=K\) this is Step~1. Let \(k<K\) and assume \eqref{eq:claim} for \(k+1\). Put \(c^\star=g_+c_{k+1}/(2\Lambda)=2c_k\), and fix \(i_1\in[(K-k)W,I']\). Every index \(i\) of the window \(i_1-W\le i<i_1\) satisfies \((K-k-1)W\le i<\iota\), so \(m_{k+1}(i)\ge c_{k+1}\), and \(\Delta_k(i)=\bar\Delta_k(i)+\xi_k(i+1)\) with \(\bar\Delta_k(i):=\E[\Delta_k(i)\mid\cG_i]\). By \eqref{eq:drift}, \(\bar\Delta_k(i)\ge g_+c_{k+1}-\Lambda m_k(i)\). Thus \(\bar\Delta_k(i)>g_+c_{k+1}/2\) whenever \(m_k(i)<c^\star\), and \(\bar\Delta_k(i)\ge-\Lambda\) always, since \(m_k(i)\le1\).
\begin{itemize}
\item If \(m_k(i)<c^\star\) for every \(i\) in the window, then by \eqref{eq:noise}
\[
 m_k(i_1)=m_k(i_1-W)+\sum_{i=i_1-W}^{i_1-1}\bar\Delta_k(i)+\sum_{l=i_1-W+1}^{i_1}\xi_k(l)\ge0+W\frac{g_+c_{k+1}}2-x\ge c^\star-x,
\]
because \(W\ge1/\Lambda\).
\item Otherwise let \(j\) be the last index of the window with \(m_k(j)\ge c^\star\). The drifts \(\bar\Delta_k(i)\), \(j<i<i_1\), are positive, so by \eqref{eq:noise}
\[
 m_k(i_1)\ge m_k(j)+\bar\Delta_k(j)+\sum_{l=j+1}^{i_1}\xi_k(l)\ge c^\star-\Lambda-x.
\]
\end{itemize}
Since \(\Lambda\le x\) for \(n\) large (\(\Lambda\) is polylogarithmic over \(n^d\), while \(x\) is an inverse polylogarithm), in both cases \(m_k(i_1)\ge c^\star-2x\). Finally \(c^\star=2c_k\) and \(2x=\kappa_n=c_0\le c_k\), so \(m_k(i_1)\ge c_k\). This proves \eqref{eq:claim}.

\emph{Step 5: back to real time.} Let \(N\) be the number of refresh events in \((s_0,s_1]\), a Poisson variable with mean \(\lambda=\mu|E|(s_1-s_0)\) independent of \(\cF_{s_0}\). By \eqref{eq:poisson}, \(\PP(N>I)\le\PP(N\ge3\lambda+n^d)\le e^{-(\ln3-1)n^d}\). Next, \(\rho_{KW}-s_0\) is a sum of \(KW\) independent exponential variables of rate \(\mu|E|\). Since \(W\le|E|/((1-p)D)+1\) and \(D\to\infty\), we have \(2KW\le|E|\) for \(n\) large, so \(1/\mu\ge2KW/(\mu|E|)\) and
\[
 \PP\bigl(\rho_{KW}>s_0+1/\mu\bigr)\le\PP\Bigl(\rho_{KW}-s_0>\frac{2KW}{\mu|E|}\Bigr)\le\Bigl(\frac2e\Bigr)^{KW}\le\frac14\exp\bigl(-n^{d/2}\bigr),
\]
by the Chernoff bound for sums of exponential variables and \(KW\ge W\ge dn^d/D\).

On \(\mathfrak B^c\), every \(\omega_i\) with \(\rho_i\le s_1\) is very nice, so \(\iota>N\). Hence on \(\mathfrak B^c\cap\{N\le I\}\) we have \(I'\ge N\). Let \(t\in[s_0+1/\mu,s_1]\) and let \(i\) be the index with \(\rho_i\le t<\rho_{i+1}\). Then \(i\le N\le I'\), and on \(\{\rho_{KW}\le s_0+1/\mu\}\) also \(i\ge KW\). By \eqref{eq:occ-m0} and \eqref{eq:claim} with \(k=0\), on \(\mathfrak B^c\cap\mathfrak N\cap\{N\le I\}\cap\{\rho_{KW}\le s_0+1/\mu\}\) we get \(\nu_t(G_t)=m_0(i)\ge c_0=\kappa_n\) for every \(t\in[s_0+1/\mu,s_1]\). The three exceptional events have conditional probabilities summing to at most \(\exp(-n^{d/2})\).
\end{proof}

\begin{remark}\label{rem:occupation}
(1) The only properties of the walk used in the proof are (DS1) and (DS2). (2) The density bound \(\nu_{s_0}\le C_0\pi\) enters only in Step~1, where it guarantees mass at least \(1/2\) at level at most \(K\); the bound on the noise in Step~3 also uses it. (3) In a static environment (\(\mu=0\)) nothing moves between levels, and the statement is empty because \(s_0+1/\mu=\infty\).
\end{remark}

\section{Covering most of the giant cluster}\label{sec:cover}

In this section we rerun the covering estimate \cite[Proposition~6.6]{pss20} with a fraction \(\delta=\delta_n\) that tends to zero, and with the evolving set started at a deterministic time \(s\) after the burn-in. As in \cite[Remark~1.4 and \S\S5--6]{pss20} we assume throughout this section that
\begin{equation}\label{eq:mu-large}
 1/\mu>(\log n)^{d+2}.
\end{equation}
Let \(b\in\N\), and put
\[
 \delta_n=(\log n)^{-b},\qquad\gamma=8d+21+2b,\qquad N'=(\log n)^\gamma n^2,\qquad T_n=(\log n)^{8d+27+\gamma}\Bigl(n^2+\frac1\mu\Bigr),
\]
and recall \(B_n=\lceil11d\log n/\mu\rceil\).

\begin{proposition}\label{prop:cover}
Assume \eqref{eq:mu-large}. For \(n\) large, every \(\eta_0\) and every integer \(s\ge B_n\) with \(\mu s\le n^3\),
\[
 \PP_{\eta_0}\Bigl(\eta:\ \Ph^\eta_{s,w}\bigl(\tau^{(s,w)}_{\delta_n}\le s+T_n\bigr)\ge1-n^{-9d}\ \text{for all }w\in V\Bigr)\ge1-n^{-9d}.
\]
\end{proposition}

For \(\theta(p)>1/2\), Peres, Sousi and Steif prove the corresponding statement with a fixed \(\delta\), from time \(0\) and with their horizon \(t(n)=(\log n)^{16d+47}(n^2+1/\mu)\) \cite[Lemma~6.5 and Proposition~6.6]{pss20}; neither of these two results uses \(\theta(p)>1/2\). We follow their proof and list the changes.

\subsection{The objects of \texorpdfstring{\cite[\S\S5--6]{pss20}}{[PSS, Sections 5-6]}}

Fix \(s\) and \(w\), and let \((S_t)_{t\in s+\N}\) be the Doob-transformed evolving set started at time \(s\) from \(\{w\}\), under \(\Ph^\eta_{s,w}\). An integer time \(t\ge s\) is \emph{good} if \(|S_t\cap G_t|\ge|S_t|/(\log n)^{4d+12}\), and a good time is \emph{excellent} if \(\sum_{x\in S_t,\,y\notin S_t}\int_t^{t+1}\eta_u(\{x,y\})\,\mathrm du\ge|\partial_{\eta_t}S_t|/2\), where \(\eta_u(\{x,y\})=0\) if \(x,y\) are not neighbours \cite[Definition~5.1]{pss20}. Let \(\tau_1<\tau_2<\cdots\) be the excellent times. As in \cite[\S2]{pss20}, let \(S^\#=S\) if \(\pi(S)\le1/2\) and \(S^\#=S^c\) otherwise, and \(Z_t=\sqrt{\pi(S_t^\#)/\pi(S_t)}\). Finally, let \(\varphi\) be the function of \cite[Lemma~6.7]{pss20}, which is decreasing and satisfies
\begin{equation}\label{eq:phi-integral}
 \int_{n^{-d}}^{1/\varepsilon^2}\frac{\mathrm du}{u\,\varphi(u)^2}\le c'\,n^2(\log n)^{2\beta}\log\frac1\varepsilon,\qquad\beta=4d+9-\frac{12}d,
\end{equation}
as computed in the proof of \cite[Proposition~6.6]{pss20}.

\subsection{Good environments}

Let \(c_1,c_2>0\) be the constants of \cite[Corollary~6.3]{pss20}, which is Pete's isoperimetric inequality \cite[Corollary~1.4]{pete08} in the form of \cite[Theorem~6.1]{pss20}, for \(\delta=1/2\) and for the exponent \(c'=20d\).

\begin{definition}\label{def:good}
The environment \(\eta\) is \emph{good at time \(s\)} if
\begin{itemize}
\item[(G1)] \(\theta n^d/2<|G_t|<3\theta n^d/2\) for all \(t\in[s,s+T_n+1]\);
\item[(G2)] for all \(t\in[s,s+T_n+1]\) and all \(A\subseteq G_t\) with \(c_1(\log n)^{d/(d-1)}\le|A|\le|G_t|/2\), we have \(|\partial_{\eta_t}A|\ge c_2|A|^{1-1/d}/\log n\);
\item[(G3)] \(\Ph^\eta_{s,w}(\tau_{N'}\le s+T_n)\ge1-n^{-10d}\) for all \(w\in V\);
\item[(G4)] \(\Ph^\eta_{s,w}(\tau_{N'}<\infty)=1\) for all \(w\in V\).
\end{itemize}
\end{definition}

For \(A\subseteq G_t\), \(\partial_{\eta_t}A\) is the edge boundary of \(A\) inside the graph \(G_t\), as in \cite[Corollary~6.3]{pss20}. Definition~\ref{def:good} replaces \cite[Definition~6.4]{pss20}: the time window starts at \(s\), (G1) is stated with the constants of Definition~\ref{def:nice}, (G2) uses \(\delta=1/2\), and (G3) uses \(N'\) and \(T_n\).

\begin{lemma}\label{lem:good}
Assume \eqref{eq:mu-large}. There is \(c_3\) such that for \(n\) large, every \(\eta_0\) and every integer \(s\ge B_n\), \(\PP_{\eta_0}(\eta\text{ is not good at time }s)\le c_3n^{-10d}\).
\end{lemma}

\begin{proof}
This is the proof of \cite[Lemma~6.5]{pss20}, with the following details.

\emph{(G1) and (G2).} Let \(\eta'\) be the stationary copy of Lemma~\ref{lem:burnin}. On \(\mathsf E_1\), which fails with probability at most \(dn^{-10d}\), \(\eta=\eta'\) on \([B_n,\infty)\supseteq[s,s+T_n+1]\). The number of refresh events in \((s,s+T_n+1]\) is Poisson with mean \(\lambda=\mu|E|(T_n+1)\le n^{d+3}\) for \(n\) large, since \(\mu\le1/2\). Apply \eqref{eq:burnin} with \(m=n^{d+4}\), together with \eqref{eq:poisson}, to the set \(\mathcal B\) of configurations that violate (a) of Definition~\ref{def:nice} or the isoperimetric property in (G2). By the proof of Lemma~\ref{lem:nice} and by \cite[Corollary~6.3]{pss20}, \(\pi_p(\mathcal B)\le n^{-20d}+c^{-1}\exp(-cn^{d/(d+1)})\). So (G1) or (G2) fails with probability at most \(dn^{-10d}+(n^{d+4}+1)\pi_p(\mathcal B)+e^{-(\ln3-1)n^d}\le(d+1)n^{-10d}\).

\emph{(G3).} By (C1) and the Markov property of the environment at the deterministic time \(s\), the walk and the evolving set started at time \(s\) from \(w\), together with the shifted environment \((\eta_{s+t})_{t\ge0}\), have under \(\PP_{\eta_0}\otimes\Ph^\eta_{s,w}\) the law of the corresponding objects started at time \(0\) from \(w\) in an environment started from \(\eta_s\). The estimates \cite[Lemmas~5.2--5.3 and Corollary~5.4]{pss20} hold for all starting points and all initial configurations, for every \(\gamma\in\N\) and \(\alpha>0\). Corollary~5.4 there, with our \(\gamma\) and \(\alpha=21d\), gives \(\E_{\eta_0}\bigl[\Ph^\eta_{s,w}(\tau_{N'}>s+T_n)\bigr]\le n^{-21d}\). By Markov's inequality and a union over \(w\), (G3) fails with probability at most \(n^{-10d}\).

\emph{(G4).} This holds almost surely, as in \cite[Lemma~6.5]{pss20}: almost surely there are infinitely many unit intervals in which all edges are open, and the corresponding integer times are excellent.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:cover}}

Let \(\eta\) be good at time \(s\); by Lemma~\ref{lem:good} it suffices to prove that then \(\Ph^\eta_{s,w}(\tau_{\delta_n}\le s+T_n)\ge1-n^{-9d}\) for every \(w\). Fix \(w\), write \(\Ph=\Ph^\eta_{s,w}\), \(\tau=\tau^{(s,w)}_{\delta_n}\), and let \(T'=s+T_n+1\) be the cut-off time.

\emph{Change 1: isoperimetry for sets of size up to \((1-\delta_n)|G_t|\).} For every \(t\in[s,T']\) and every set \(A\subseteq G_t\) with \(c_1(\log n)^{d/(d-1)}\le|A|\le(1-\delta_n)|G_t|\),
\begin{equation}\label{eq:iso2}
 |\partial_{\eta_t}A|\ge c_2\,\delta_n\,|A|^{1-1/d}/\log n .
\end{equation}
If \(|A|\le|G_t|/2\) this is (G2), since \(\delta_n\le1\). If \(|A|>|G_t|/2\), let \(A'=G_t\setminus A\). An open edge with one endpoint in \(A\) has its other endpoint in \(G_t\), so \(\partial_{\eta_t}A=\partial_{\eta_t}A'\). Moreover \(\delta_n|G_t|\le|A'|<|G_t|/2\), and \(\delta_n|G_t|\ge\delta_n\theta n^d/2\ge c_1(\log n)^{d/(d-1)}\) for \(n\) large by (G1). So by (G2), \(|\partial_{\eta_t}A|\ge c_2(\delta_n|G_t|)^{1-1/d}/\log n\ge c_2\delta_n|A|^{1-1/d}/\log n\).

\emph{Change 2: the drift.} We claim that for \(n\) large and \(1\le i<N'\), almost surely,
\begin{equation}\label{eq:drift-Z}
 \Eh\bigl[Z_{\tau_{i+1}}\one(\tau\wedge T'>\tau_{i+1})\bigm|\cF^S_{\tau_i}\bigr]\le Z_{\tau_i}\one(\tau\wedge T'>\tau_i)\Bigl(1-\delta_n^2\,\varphi\bigl(Z_{\tau_i}^{-2}\bigr)^2\Bigr),
\end{equation}
where \(\cF^S\) is the filtration of the evolving set. This is \cite[Lemma~6.7]{pss20} with \(\tau_\delta\), \(t(n)\), \(N\) and \(\varphi\) replaced by \(\tau\), \(T'\), \(N'\) and \(\delta_n\varphi\), and its proof carries over as follows. Steps (6.3)--(6.8) there use only that \(Z\) is a positive supermartingale \cite[Lemma~2.3]{pss20}, that \(\tau_{N'}<\infty\) (by (G4)), that the walk stays put during a unit time interval with probability at least \(e^{-1}\), and the definition of excellent times. The bound (6.9) there uses that \(|G_t|\) is of order \(n^d\), which (G1) provides. The bounds (6.10) and (6.11) there are applied at an excellent time \(t<\tau\wedge T'\); there \(|G_t\cap S_t|<(1-\delta_n)|G_t|\) and \(t\in[s,T']\), so \eqref{eq:iso2} applies to \(A=G_t\cap S_t\) in place of (2) of \cite[Definition~6.4]{pss20}, at the cost of a factor \(\delta_n\). Since \(\delta_n\le1\), each of (6.9)--(6.11) holds with the right-hand side multiplied by \(\delta_n\), and \eqref{eq:drift-Z} follows.

\emph{Change 3: the number of excellent times.} Let \(Y_i=Z_{\tau_i}\one(\tau\wedge T'>\tau_i)\), and \(f(y)=\delta_n^2\varphi(1/y^2)^2\) for \(y>0\), \(f(0)=0\). By \eqref{eq:drift-Z} and the tower property, \(\Eh[Y_{i+1}\mid Y_i]\le Y_i(1-f(Y_i))\) for \(1\le i<N'\), and \(Y_1\le n^{d/2}\) because \(\pi(S)\ge n^{-d}\) for nonempty \(S\). Since \(\delta_n\varphi\) is decreasing, \(f\) is increasing, as \cite[Lemma~11(iii)]{mp05} requires. That lemma gives \(\Eh[Y_k]\le\varepsilon\) for every \(k\le N'\) with \(k-1\ge\int_\varepsilon^{n^{d/2}}\mathrm dz/(zf(z))\). By the substitution \(u=1/z^2\) and \eqref{eq:phi-integral},
\[
 \int_\varepsilon^{n^{d/2}}\frac{\mathrm dz}{zf(z)}=\frac1{2\delta_n^2}\int_{n^{-d}}^{1/\varepsilon^2}\frac{\mathrm du}{u\,\varphi(u)^2}\le\frac{c'}2\,(\log n)^{2b}\,n^2(\log n)^{2\beta}\log\frac1\varepsilon .
\]
With \(\varepsilon=n^{-10d}\) the right-hand side is at most \(c''n^2(\log n)^{2\beta+1+2b}\). Since \(\gamma=8d+21+2b>2\beta+1+2b\), we have \(N'-1\ge c''n^2(\log n)^{2\beta+1+2b}\) for \(n\) large, and hence
\begin{equation}\label{eq:EZ}
 \Eh\bigl[Z_{\tau_{N'}}\one(\tau\wedge T'>\tau_{N'})\bigr]\le n^{-10d}.
\end{equation}

\emph{Change 4: the last step.} If \(\tau_{N'}\le s+T_n\) and \(\tau>s+T_n\), then \(\tau\wedge T'>\tau_{N'}\). On \(\{\tau\wedge T'>\tau_{N'}\}\), either \(\pi(S_{\tau_{N'}})\le1/2\), and then \(Z_{\tau_{N'}}=\pi(S_{\tau_{N'}})^{-1/2}\ge\sqrt2\); or \(\pi(S_{\tau_{N'}})>1/2\), and then \(|S^c_{\tau_{N'}}|\ge|G_{\tau_{N'}}\setminus S_{\tau_{N'}}|>\delta_n|G_{\tau_{N'}}|\ge\delta_n\theta n^d/2\) by (G1), so \(Z_{\tau_{N'}}\ge\pi(S^c_{\tau_{N'}})^{1/2}\ge(\delta_n\theta/2)^{1/2}\). By Markov's inequality, \eqref{eq:EZ} and (G3),
\[
 \Ph(\tau>s+T_n)\le\Ph(\tau_{N'}>s+T_n)+\Ph(\tau\wedge T'>\tau_{N'})\le n^{-10d}+n^{-10d}\Bigl(2^{-1/2}+\Bigl(\frac2{\delta_n\theta}\Bigr)^{1/2}\Bigr)\le n^{-9d}
\]
for \(n\) large, because \(\delta_n^{-1/2}\) is polylogarithmic. This proves Proposition~\ref{prop:cover}.\qed

\begin{remark}\label{rem:burnin}
All evolving sets in this paper are started at integer times \(s\ge B_n\), after the burn-in period in which every edge refreshes with high probability (Lemma~\ref{lem:burnin}); from then on the environment agrees with a stationary one. Peres, Sousi and Steif proceed in the same way in the proof of \cite[Theorem~1.6]{pss20}, where each evolving set is started at a time after which all edges have refreshed. The covering times in Section~\ref{sec:overlap} are therefore those of evolving sets started at \(s=B_n\) and at a later deterministic time.
\end{remark}

\section{Overlap at a deterministic time}\label{sec:overlap}

\subsection{Parameters}

Apply Lemma~\ref{lem:nice} with \(A=10d+5\); this fixes \(c_*\) and \(K=K(d,p)\), hence \(r_K\), \(D\) and \(\kappa_n\) (Sections~\ref{sec:levels} and~\ref{sec:occupation}). Let
\[
 \tilde\kappa_n=(\log n)^{-dK-1}\le\kappa_n,\qquad b=dK+2,\qquad\delta_n=(\log n)^{-b},
\]
so that \(\delta_n\le\tilde\kappa_n/12\) for \(n\) large, and let \(\gamma\), \(N'\) and \(T_n\) be as in Section~\ref{sec:cover} for this \(b\). We use the integer times
\[
 B_n=\Bigl\lceil\frac{11d\log n}\mu\Bigr\rceil,\qquad R_1=B_n+\lceil T_n\rceil,\qquad R_2=R_1+\lceil1/\mu\rceil,\qquad R=R_2+\lceil T_n\rceil .
\]
For \(n\) large, \(R\le4T_n\) and \(\mu R\le n^3\), since \(\mu\le1/2\). Recall that \(\varrho^x_t=P^\eta_x(X_t\in\cdot)\) and \(C_0=4/\theta\).

\begin{proposition}\label{prop:overlap}
Assume \eqref{eq:mu-large}. For \(n\) large and every \(\eta_0\),
\[
 \PP_{\eta_0}\Bigl(\eta:\ \ov\bigl(\varrho^x_R,\varrho^y_R\bigr)\ge\frac{\theta\tilde\kappa_n}9\ \text{for all }x,y\in V\Bigr)\ge1-n^{-8d}.
\]
\end{proposition}

\subsection{The good event}

For \(x\in V\) define the random measure
\begin{equation}\label{eq:nux}
 \nu^x=\sum_{w\in V}\varrho^x_{B_n}(w)\,\Ph^\eta_{B_n,w}\bigl(X_{R_1}\in\cdot,\ \tau^{(B_n,w)}_{\delta_n}\le R_1\bigr),
\end{equation}
which depends on \(\eta\) only through \((\eta_u)_{u\le R_1}\) and is therefore \(\cF_{R_1}\)-measurable. Let
\[
 H_x=\bigl\{\eta_t\text{ is nice for every integer }t\in[B_n,R_1]\bigr\}\cap\bigl\{\nu^x(V)\ge3/4\bigr\}\in\cF_{R_1},
\]
and \(\bar\nu^x=\nu^x\) on \(H_x\), \(\bar\nu^x=\pi\) on \(H_x^c\). Then \(\bar\nu^x\) is \(\cF_{R_1}\)-measurable and has mass at least \(3/4\). Moreover \(\bar\nu^x\le C_0\pi\): on \(H_x^c\) because \(C_0\ge1\), and on \(H_x\) by Lemma~\ref{lem:density} (with \(t=R_1\)) applied to each term of \eqref{eq:nux}, since a convex combination of measures bounded by \(C_0\pi\) is bounded by \(C_0\pi\).

Let \(\mathfrak E=\mathsf E_1\cap\mathsf E_2\cap\mathsf E_3\cap\mathsf E_4\), where:
\begin{itemize}
\item \(\mathsf E_1\) is the event of Lemma~\ref{lem:burnin} that every edge refreshes during \([0,B_n]\); \(\PP_{\eta_0}(\mathsf E_1^c)\le dn^{-10d}\).
\item \(\mathsf E_2\) is the event that every configuration \(\eta_t\), \(t\in[B_n,R]\), is very nice. On \(\mathsf E_1\), \(\eta\) agrees on \([B_n,R]\) with the stationary copy \(\eta'\) of Lemma~\ref{lem:burnin}. The number of refresh events in \((B_n,R]\) is Poisson with mean at most \(\mu|E|R\le dn^{d+3}\). By \eqref{eq:burnin} with \(m=n^{d+4}\), \eqref{eq:poisson} and Lemma~\ref{lem:nice},
\[
 \PP_{\eta_0}(\mathsf E_1\cap\mathsf E_2^c)\le(n^{d+4}+1)\,n^{-10d-5}+e^{-(\ln3-1)n^d}\le n^{-9d}.
\]
\item \(\mathsf E_3\) is the intersection of the events of Proposition~\ref{prop:cover} for \(s=B_n\) and for \(s=R_2\); both are integers at least \(B_n\) with \(\mu s\le n^3\). So \(\PP_{\eta_0}(\mathsf E_3^c)\le2n^{-9d}\).
\item \(\mathsf E_4=\bigcap_{x\in V}\mathsf E_{4,x}\), where \(\mathsf E_{4,x}^c\) is the event of Proposition~\ref{prop:occupation} for \((s_0,s_1)=(R_1,R)\) and the measure \(\bar\nu^x\): the configurations \(\eta_t\), \(t\in[R_1,R]\), are all very nice and \(\bar\nu^x P^\eta_{R_1,t}(G_t)<\kappa_n\) for some \(t\in[R_1+1/\mu,R]\). Since \(\mu(R-R_1)\le n^3\) and \(\bar\nu^x\) satisfies the hypotheses of Proposition~\ref{prop:occupation} surely, \(\PP_{\eta_0}(\mathsf E_4^c)\le n^d\exp(-n^{d/2})\).
\end{itemize}
Hence \(\PP_{\eta_0}(\mathfrak E^c)\le dn^{-10d}+n^{-9d}+2n^{-9d}+n^de^{-n^{d/2}}\le n^{-8d}\) for \(n\) large.

We also have \(\mathsf E_2\cap\mathsf E_3\subseteq H_x\) for every \(x\). Indeed \(\mathsf E_2\) gives the niceness part. On \(\mathsf E_3\), the event of Proposition~\ref{prop:cover} for \(s=B_n\) gives \(\Ph^\eta_{B_n,w}(\tau^{(B_n,w)}_{\delta_n}\le B_n+T_n)\ge1-n^{-9d}\) for every \(w\), and \(R_1\ge B_n+T_n\), so \(\nu^x(V)\ge1-n^{-9d}\ge3/4\). In particular \(\bar\nu^x=\nu^x\) on \(\mathfrak E\).

\subsection{Proof of Proposition~\ref{prop:overlap}}

Fix \(\eta\in\mathfrak E\) and \(x,y\in V\).

\emph{The first walker: density and occupation.} Put \(\nu^x_t=\nu^xP^\eta_{R_1,t}\) for \(t\ge R_1\). By (C1), \(P^\eta_{B_n,R_1}(w,\cdot)=\Ph^\eta_{B_n,w}(X_{R_1}\in\cdot)\), so \(\nu^x\le\sum_w\varrho^x_{B_n}(w)P^\eta_{B_n,R_1}(w,\cdot)=\varrho^x_{R_1}\), and hence
\begin{equation}\label{eq:nu-le-rho}
 \nu^x_t\le\varrho^x_t\qquad(t\ge R_1).
\end{equation}
By Lemma~\ref{lem:density} and \(\mathsf E_2\), \(\nu^x_t\le C_0\pi\) for all \(t\ge R_1\). Since \(\bar\nu^x=\nu^x\) and the configurations on \([R_1,R]\) are very nice, \(\mathsf E_{4,x}\) gives
\begin{equation}\label{eq:occ}
 \nu^x_t(G_t)\ge\kappa_n\qquad\text{for every }t\in[R_2,R],
\end{equation}
because \(R_2\ge R_1+1/\mu\).

\emph{The second walker: covering at a stopping time.} For \(w\in V\) write \(\tau^w=\tau^{(R_2,w)}_{\delta_n}\). By (C1) and Lemma~\ref{lem:decomp} with \(s=R_2\) and \(r=R\),
\begin{equation}\label{eq:second}
 \varrho^y_R=\sum_w\varrho^y_{R_2}(w)P^\eta_{R_2,R}(w,\cdot)\ge\sum_w\varrho^y_{R_2}(w)\,\Ph^\eta_{R_2,w}\bigl(X_R\in\cdot,\tau^w\le R\bigr)=\sum_{(w,u,S)}\lambda_{w,u,S}\,U_SP^\eta_{u,R},
\end{equation}
where \(\lambda_{w,u,S}=\varrho^y_{R_2}(w)\,\Ph^\eta_{R_2,w}(\tau^w=u,S_u=S)\) for \(w\in V\), integers \(u\in[R_2,R]\) and \(S\subseteq V\). By \(\mathsf E_3\) (for \(s=R_2\)) and \(R\ge R_2+T_n\), the weights satisfy \(\sum\lambda_{w,u,S}=\sum_w\varrho^y_{R_2}(w)\Ph^\eta_{R_2,w}(\tau^w\le R)\ge1-n^{-9d}\).

\emph{Overlap at the covering time.} Fix \((w,u,S)\) with \(\lambda_{w,u,S}>0\). Then \(u\) is an integer in \([R_2,R]\) and \(|S\cap G_u|\ge(1-\delta_n)|G_u|\). For \(z\in G_u\cap S\) we have \(U_S(z)=1/|S|\ge n^{-d}\ge\nu^x_u(z)/C_0\), since \(\nu^x_u\le C_0n^{-d}\) and \(C_0\ge1\); so \(\min(\nu^x_u(z),U_S(z))\ge\nu^x_u(z)/C_0\). Using \eqref{eq:occ}, \(\nu^x_u\le C_0n^{-d}\), \(|G_u\setminus S|\le\delta_n|G_u|\le\frac{3\theta}2\delta_nn^d\) by (a) of Definition~\ref{def:nice}, and \(C_0=4/\theta\),
\[
 \ov(\nu^x_u,U_S)\ge\frac1{C_0}\,\nu^x_u(G_u\cap S)\ge\frac1{C_0}\Bigl(\kappa_n-C_0n^{-d}|G_u\setminus S|\Bigr)\ge\frac\theta4\bigl(\kappa_n-6\delta_n\bigr)\ge\frac{\theta\kappa_n}8,
\]
where the last step uses \(6\delta_n\le\tilde\kappa_n/2\le\kappa_n/2\).

\emph{Transport to the deterministic time \(R\).} For each \((w,u,S)\) as above, \(\varrho^x_R=\varrho^x_uP^\eta_{u,R}\ge\nu^x_uP^\eta_{u,R}\) by \eqref{eq:nu-le-rho}. By (O3) and \eqref{eq:second}, then (O2), then (O3) and (O1),
\[
 \ov(\varrho^x_R,\varrho^y_R)\ge\sum\lambda_{w,u,S}\,\ov\bigl(\varrho^x_R,U_SP^\eta_{u,R}\bigr)\ge\sum\lambda_{w,u,S}\,\ov\bigl(\nu^x_uP^\eta_{u,R},U_SP^\eta_{u,R}\bigr)\ge\sum\lambda_{w,u,S}\,\ov(\nu^x_u,U_S).
\]
The right-hand side is at least \((1-n^{-9d})\,\theta\kappa_n/8\ge\theta\tilde\kappa_n/9\). This holds for every \(\eta\in\mathfrak E\) and all \(x,y\), which proves the proposition.\qed

\begin{remark}
The time \(u\) at which the two laws are compared is a stopping time of the second walker's evolving set, and it is not known in advance. This is why \eqref{eq:occ} is needed for all \(t\in[R_2,R]\) at once, quenched; an annealed bound on \(P(X_t\in G_t)\) at each fixed \(t\) would not suffice.
\end{remark}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection{Rounds}

The following lemma is \cite[Lemma~6.10]{pss20}, rerun with an overlap \(q\) that may tend to zero and with a deterministic round length.

\begin{lemma}\label{lem:rounds}
Let \(R>0\) be deterministic and \(q\in(0,1)\), both possibly depending on \(n\). Suppose that for every \(\eta_0\)
\[
 \PP_{\eta_0}\Bigl(\eta:\ \TV{P^\eta_x(X_R\in\cdot)-P^\eta_y(X_R\in\cdot)}\le1-q\ \text{for all }x,y\in V\Bigr)\ge\frac12 .
\]
Let \(k=\lceil56d\log n/q\rceil\). Then for all \(n\ge2\), all \(x,y\in V\) and all \(\eta_0\),
\[
 \PP_{\eta_0}\Bigl(\eta:\ \TV{P^\eta_x(X_{kR}\in\cdot)-P^\eta_y(X_{kR}\in\cdot)}>n^{-3d}\Bigr)\le n^{-3d}.
\]
\end{lemma}

\begin{proof}
For a fixed environment \(\eta\), we construct a coupling of two walks \(X,Y\) in \(\eta\) observed at the times \(iR\), \(i\ge0\), started from \(X_0=x\) and \(Y_0=y\). Given \((X_{jR},Y_{jR})_{j<i}\), if \(X_{(i-1)R}=Y_{(i-1)R}\) we let \(X_{iR}=Y_{iR}\) be drawn from \(P^\eta_{(i-1)R,iR}(X_{(i-1)R},\cdot)\); otherwise we draw \((X_{iR},Y_{iR})\) from an optimal coupling of \(P^\eta_{(i-1)R,iR}(X_{(i-1)R},\cdot)\) and \(P^\eta_{(i-1)R,iR}(Y_{(i-1)R},\cdot)\). Then \(X_{iR}\) and \(Y_{iR}\) have the quenched laws \(P^\eta_x(X_{iR}\in\cdot)\) and \(P^\eta_y(X_{iR}\in\cdot)\). Let \(\mathbf P\) be the joint law of \(\eta\) under \(\PP_{\eta_0}\) and of this coupling, and let \(\mathcal H_i\) be the \(\sigma\)-field generated by \((\eta_t)_{t\le iR}\) and \((X_{jR},Y_{jR})_{j\le i}\).

Call round \(i\) \emph{good} if \(\TV{P^\eta_{(i-1)R,iR}(u,\cdot)-P^\eta_{(i-1)R,iR}(v,\cdot)}\le1-q\) for all \(u,v\in V\), and let \(g_i\) be its indicator; \(g_i\) is \(\mathcal H_i\)-measurable. Given \(\mathcal H_{i-1}\), the environment after time \((i-1)R\) has law \(\PP_{\eta_{(i-1)R}}\), shifted in time, because the walks up to round \(i-1\) depend on the environment only up to time \((i-1)R\). By the hypothesis, applied with \(\eta_0\) replaced by \(\eta_{(i-1)R}\),
\begin{equation}\label{eq:good-round}
 \mathbf P(g_i=1\mid\mathcal H_{i-1})\ge\frac12 .
\end{equation}
Moreover, given \(\mathcal H_{i-1}\) and the environment during round \(i\), two walks that have not met by time \((i-1)R\) are still apart at time \(iR\) with probability at most \(1-q\) if round \(i\) is good, and at most \(1\) otherwise.

Let \(U_i=\one(X_{iR}\neq Y_{iR})\) and \(\Gamma_i=g_1+\dots+g_i\). By the last observation, \(M_i=U_i(1-q)^{-\Gamma_i}\) satisfies \(\mathbf E[M_i\mid\mathcal H_{i-1}]\le M_{i-1}\), so \(\mathbf E[M_k]\le M_0\le1\) and
\[
 \mathbf P\bigl(U_k=1,\ \Gamma_k\ge k/4\bigr)\le(1-q)^{k/4}\le e^{-qk/4}\le n^{-14d}.
\]
By \eqref{eq:good-round}, \(\Gamma_k\) stochastically dominates a Binomial\((k,1/2)\) variable \(\mathrm{Bin}_k\). Indeed, for every integer \(m\),
\begin{align*}
 \mathbf P(\Gamma_k\le m\mid\mathcal H_{k-1})&=\one(\Gamma_{k-1}\le m-1)+\mathbf P(g_k=0\mid\mathcal H_{k-1})\,\one(\Gamma_{k-1}=m)\\
 &\le\tfrac12\bigl[\one(\Gamma_{k-1}\le m)+\one(\Gamma_{k-1}\le m-1)\bigr],
\end{align*}
so by induction on \(k\), \(\mathbf P(\Gamma_k\le m)\le\frac12[\PP(\mathrm{Bin}_{k-1}\le m)+\PP(\mathrm{Bin}_{k-1}\le m-1)]=\PP(\mathrm{Bin}_k\le m)\). (Alternatively, the Azuma--Hoeffding inequality \cite{azu67,hoe63} applies to the martingale \(\Gamma_i-\sum_{j\le i}\mathbf P(g_j=1\mid\mathcal H_{j-1})\), whose increments lie in intervals of length one.) Hoeffding's inequality \cite{hoe63} for the binomial gives
\[
 \mathbf P(\Gamma_k<k/4)\le\PP(\mathrm{Bin}_k<k/4)\le\exp\bigl(-2(k/4)^2/k\bigr)=e^{-k/8}\le n^{-7d}.
\]
So \(\mathbf P(X_{kR}\neq Y_{kR})\le n^{-14d}+n^{-7d}\le n^{-6d}\). For each \(\eta\), the coupling bounds the quenched distance: \(\TV{P^\eta_x(X_{kR}\in\cdot)-P^\eta_y(X_{kR}\in\cdot)}\le\mathbf P(X_{kR}\neq Y_{kR}\mid\eta)\). Taking expectations over \(\eta\) and applying Markov's inequality, the \(\PP_{\eta_0}\)-probability that this distance exceeds \(n^{-3d}\) is at most \(n^{3d}\cdot n^{-6d}=n^{-3d}\).
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(K=K(d,p)\) be as fixed in Section~\ref{sec:overlap} and \(a=16d+55+3dK\).

\emph{The case \(1/\mu\le(\log n)^{d+2}\).} This case follows from the result of \cite{pss18} recalled as \cite[Theorem~1.2]{pss20}, as in \cite[Remark~1.4]{pss20}; that result holds for every \(p\in(0,1)\) and does not use \(\theta(p)>1/2\). By \cite[(1.1)]{pss20}, there is \(C=C(d,p)\) such that for all \(x\), \(\eta_0\) and \(\varepsilon\in(0,1)\),
\[
 \PP_{\eta_0}\Bigl(\eta:\ \tmix(\varepsilon,x,\eta)\ge\frac{Cn^2\log(1/\varepsilon)}{\mu^4}\Bigr)\le\varepsilon .
\]
Note the fourth power of \(\mu\) in the denominator. With \(\varepsilon=n^{-3d}\) and \(1/\mu\le(\log n)^{d+2}\), the time bound is at most \(3dC\,n^2(\log n)^{4d+9}<(\log n)^{4d+10}n^2\le(\log n)^a(n^2+1/\mu)\) for \(n\) large, since \(a\ge4d+10\). A union bound over the \(n^d\) starting points shows that the event in \eqref{eq:main} has probability at most \(n^{-2d}\le n^{-d}\).

\emph{The case \(1/\mu>(\log n)^{d+2}\).} By Proposition~\ref{prop:overlap}, for \(n\) large and every \(\eta_0\), with \(\PP_{\eta_0}\)-probability at least \(1-n^{-8d}\ge1/2\) we have \(\TV{\varrho^x_R-\varrho^y_R}=1-\ov(\varrho^x_R,\varrho^y_R)\le1-q_n\) for all \(x,y\), where \(q_n=\theta\tilde\kappa_n/9\). So Lemma~\ref{lem:rounds} applies with \(R\) and \(q=q_n\). With \(k=\lceil56d\log n/q_n\rceil\) and a union bound over the \(n^{2d}\) pairs \((x,y)\),
\[
 \PP_{\eta_0}\Bigl(\eta:\ \max_{x,y}\TV{\varrho^x_{kR}-\varrho^y_{kR}}>n^{-3d}\Bigr)\le n^{-d}.
\]
Since \(\pi\) is stationary for the quenched kernels, \(\pi=\sum_y\pi(y)\varrho^y_t\), and so \(\TV{\varrho^x_t-\pi}\le\max_y\TV{\varrho^x_t-\varrho^y_t}\). Hence \(\tmix(n^{-3d},\eta)\le kR\) outside the event above. Finally, \(k\le505\,d\,\theta^{-1}(\log n)^{dK+2}\) and \(R\le4T_n=4(\log n)^{16d+52+2dK}(n^2+1/\mu)\), because \(8d+27+\gamma=16d+48+2b=16d+52+2dK\). So
\[
 kR\le2020\,d\,\theta^{-1}(\log n)^{16d+54+3dK}\Bigl(n^2+\frac1\mu\Bigr)<(\log n)^a\Bigl(n^2+\frac1\mu\Bigr)
\]
for \(n\) large. Taking \(n\) large enough for both cases proves the theorem.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{enumerate}
\item \emph{Occupation of the giant cluster.} The proof gives more than mixing. Assume \eqref{eq:mu-large}. By \eqref{eq:nu-le-rho} and \eqref{eq:occ}, on the event \(\mathfrak E\) of Section~\ref{sec:overlap}, which has probability at least \(1-n^{-8d}\), every walker satisfies \(P^\eta_x(X_t\in G_t)\ge\kappa_n\) at all times \(t\in[R_2,R]\) simultaneously, whatever its starting point. Peres, Sousi and Steif bound the time needed to hit the giant cluster \cite[\S4]{pss20}; the statement here concerns being in the giant cluster at fixed times, uniformly over a long interval, for typical environments.
\item \emph{Where the polylogarithmic factors come from.} Besides the factors inherited from \cite{pss20}, the occupation probability \(\kappa_n\asymp(\log n)^{-dK}\) is the price of the worst-case bound \(D\asymp(\log n)^d\) on the number of edges whose refresh can change the level of a given vertex, and it forces \(\delta_n\) and the overlap \(q_n\) to be inverse polylogarithms. We have not tried to reduce these losses, and Theorem~\ref{thm:main} makes no claim about the order \(n^2+1/\mu\).
\item \emph{Inherited dependence.} Theorem~\ref{thm:main} uses \cite[Theorem~6.1 and Corollary~6.3]{pss20} with polynomially small failure probability, which rests on \cite[Remark~6.2]{pss20} about Pete's proof \cite{pete08}; the theorems of \cite{pss20} rely on the same input.
\item \emph{The role of the walk.} Proposition~\ref{prop:occupation} uses only that the quenched kernels are doubly stochastic and do not move mass between open clusters, (DS1) and (DS2).
\end{enumerate}

\clearpage
{\raggedright

}
\end{document}